\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\eu}{\phi_{\mathrm E}}
\newcommand{\Tot}{\mathcal T}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\file}[1]{{\def\_{\textunderscore\allowbreak}\texttt{#1}}}

\begin{document}

\hypersetup{pdftitle={Many odd-power reciprocal sums of Lucas sequences are irrational},pdfauthor={Shawn Krisman}}
\title[Odd-power reciprocal sums of Lucas sequences]{Many odd-power reciprocal sums\\ of Lucas sequences are irrational}

\author{Shawn Krisman}

\subjclass[2020]{Primary 11J72; Secondary 11B39, 11R11, 33D15}
\keywords{Lucas sequences, Fibonacci numbers, reciprocal sums, Lambert series, irrationality, linear independence,
Nesterenko's criterion}

\begin{abstract}
Let $a\ge3$, let $U_0=0$, $U_1=1$, $U_{n+1}=aU_n-U_{n-1}$, and let $\delta=\pm1$. We prove that $1$ and the numbers
$\sum_{n\ge1}\delta^n/U_n^l$, $l=1,3,\dots,A-1$, span a $\QQ$-vector space of dimension at least
$(\pi/\sqrt{12+\pi^2}+o(1))\sqrt A$. So infinitely many of these sums with $l$ odd are irrational, for instance
infinitely many of $\sum_n1/F_{2n}^l$. With the known linear independence of $1$, $\sum_n\delta^n/U_n$ and
$\sum_n\delta^n/U_n^3$, one of $\sum_n\delta^n/U_n^l$, $l=5,7,\dots,23$, lies outside the span of these three numbers.
The proof adapts the author's construction for odd $q$-zeta values at real quadratic units, with a weighted bilateral
sum. No single sum such as $\sum_n1/U_n^5$ is decided, and sequences of norm $-1$, such as the Fibonacci numbers, are
not covered.
\end{abstract}

\maketitle

\section{Introduction}

Fix an integer $a\ge3$ and let $U_0=0$, $U_1=1$, $U_{n+1}=aU_n-U_{n-1}$. Then
$U_n=(\eta^n-\eta^{-n})/(\eta-\eta^{-1})$ with $\eta=(a+\sqrt{a^2-4})/2>1$, a unit of norm $+1$ of
$K=\QQ(\sqrt{a^2-4})$, and every unit $\eta>1$ of norm $+1$ of a real quadratic field arises in this way, with
$a=\eta+\eta^{-1}$. Examples are $U_n=F_{2n}$ ($a=3$), $U_n=F_{kn}/F_k$ for even $k$ ($a=L_k$) and $U_n=\cP_{2n}/2$,
where $\cP_n$ are the Pell numbers ($a=6$). Let $\delta\in\{1,-1\}$ and, for even $A\ge4$ and $1\le r<A/2$,
\[
\tau(A,r)=\frac{4\pi^2r(A-2r)-12A}{12A+\pi^2(A+4r^2)}.
\]

\begin{theorem}\label{thm:lucas}
For every even $A\ge4$ and every integer $r$ with $1\le r<A/2$,
\[
\dim_\QQ\Bigl(\QQ+\sum_{\substack{1\le l\le A-1\\ l\text{ odd}}}\QQ\sum_{n\ge1}\frac{\delta^n}{U_n^l}\Bigr)\ge1+\tau(A,r).
\]
As $A\to\infty$ through even integers, this dimension is at least $(\pi/\sqrt{12+\pi^2}+o(1))\sqrt A=
(0.67178\ldots+o(1))\sqrt A$. In particular, at least $\lceil1+\tau(A,r)\rceil-1$ of the numbers
$\sum_n\delta^n/U_n^l$ with odd $l\le A-1$ are irrational, and infinitely many of the numbers $\sum_n\delta^n/U_n^l$,
$l$ odd, are irrational.
\end{theorem}

The function $\tau$ is that of the author's dimension bound for odd $q$-zeta values at real quadratic units
\cite[Theorem~1.1]{Kri26c}. The bound depends neither on $a$ nor on $\delta$.

\begin{corollary}\label{cor:table}
Let $A_k$ be the smallest even $A$ with $\max_r(1+\tau(A,r))>k-1$, so that Theorem~\ref{thm:lucas} gives $\dim\ge k$
for the sums with odd $l\le A_k-1$. For $2\le k\le11$ the values are those of Table~\ref{tab:thresholds}, attained
at $r=k-1$; at every even $A<A_k$ and every $r$, $1+\tau(A,r)\le k-1$.
\end{corollary}

\begin{table}[ht]
\centering
\small
\begin{tabular}{cccc@{\qquad}cccc}
\toprule
$k$ & $A_k$ & $r$ & $1+\tau(A_k,r)$ & $k$ & $A_k$ & $r$ & $1+\tau(A_k,r)$\\
\midrule
2 & 4 & 1 & 1.2438 & 7 & 88 & 6 & 6.0650\\
3 & 12 & 2 & 2.1601 & 8 & 118 & 7 & 7.0518\\
4 & 24 & 3 & 3.0948 & 9 & 152 & 8 & 8.0296\\
5 & 40 & 4 & 4.0358 & 10 & 190 & 9 & 9.0012\\
6 & 62 & 5 & 5.0635 & 11 & 234 & 10 & 10.0097\\
\bottomrule
\end{tabular}
\caption{Thresholds of Corollary~\ref{cor:table}.}
\label{tab:thresholds}
\end{table}

For the first new cases we use the following result, proved with a Lean formalisation in \cite{Kri26d}: \emph{the
numbers $1$, $\sum_n\delta^n/U_n$ and $\sum_n\delta^n/U_n^3$ are linearly independent over $\QQ$.} Let $V_3$ be their
$\QQ$-span, so $\dim_\QQ V_3=3$.

\begin{corollary}\label{cor:24}
\textup{(1)} At least one of the numbers $\sum_n\delta^n/U_n^l$ with $l\in\{5,7,\dots,23\}$ lies outside
$V_3$; in particular it is irrational. \textup{(2)} At least two of the numbers $\sum_n\delta^n/U_n^l$, $l\in\{5,7,\dots,39\}$,
are linearly independent modulo $V_3$. \textup{(3)} In general, the $\sum_n\delta^n/U_n^l$ with $l$ odd,
$5\le l\le A_k-1$, span a space of dimension at least $k-3$ modulo $V_3$.
\end{corollary}

At $A=12$ Theorem~\ref{thm:lucas} gives $\dim\ge3$, which is contained in \cite{Kri26d}; part (1), from $A=24$, is the
first finite statement that goes beyond it.

\begin{corollary}\label{cor:examples}
Theorem~\ref{thm:lucas} and Corollaries~\ref{cor:table} and~\ref{cor:24} hold for $\sum_n1/F_{2n}^l$ and
$\sum_n(-1)^n/F_{2n}^l$, for $\sum_n\delta^n/F_{kn}^l$ with $k\ge2$ even, and for $\sum_n\delta^n/\cP_{2n}^l$. For
instance, one of $\sum_n1/F_{2n}^l$, $l\in\{5,7,\dots,23\}$, lies outside $\QQ+\QQ\sum_n1/F_{2n}+\QQ\sum_n1/F_{2n}^3$.
\end{corollary}

\subsection*{The Lambert form}
For $0<|\nu|<1$ and odd $j\ge1$ put
\[
W_j(\nu)=\sum_{\substack{m\ge1\\ m\text{ odd}}}\frac{m^{j-1}\nu^m}{1-\nu^m}=\zeta_\nu(j)-2^{j-1}\zeta_{\nu^2}(j),
\qquad\zeta_q(j)=\sum_{m\ge1}\frac{m^{j-1}q^m}{1-q^m}.
\]

\begin{theorem}\label{thm:lambert}
Let $d\ge2$ be squarefree, $K=\QQ(\sqrt d)$, and let $\nu\in\cO_K^\times$ have norm $+1$ and $0<|\nu|<1$. For every
even $A\ge4$ and every integer $r$ with $1\le r<A/2$,
\[
\dim_\QQ\Bigl(\QQ+\sum_{\substack{1\le j\le A-1\\ j\text{ odd}}}\QQ\sqrt d\,W_j(\nu)\Bigr)\ge1+\tau(A,r).
\]
\end{theorem}

Theorems~\ref{thm:lucas} and~\ref{thm:lambert} are equivalent by an elementary change of basis (Lemma~\ref{lem:basis},
Remark~\ref{rem:equiv}). Theorem~\ref{thm:lambert} does not follow from \cite[Theorem~1.1]{Kri26c}, which concerns
$1,\sqrt d\,\zeta_q(3),\dots,\sqrt d\,\zeta_q(A-1)$ at one unit $q$: the $W_j(\nu)$ mix the units $\nu$ and $\nu^2$, and
$j=1$ occurs.

\subsection*{The method}
In \cite{Kri26c} the rational function $R_n(T;q)$ of Krattenthaler, Rivoal and Zudilin \cite[\S3]{KRZ06} is summed
over $q^k$ and $q^{-n-k}$, $k\ge1$, with opposite signs. This gives linear forms in the odd $\zeta_q(l)$ whose
coefficients are invariant or anti-invariant under $q\mapsto1/q$, up to a power of $q$. At a unit of norm $+1$, where
Galois conjugation is $q\mapsto1/q$, integer forms in the numbers $\sqrt d\,\zeta_q(l)$ are then small at both real
places, and Nesterenko's criterion applies. We keep the rational function and its partial-fraction coefficients, at
$q=\nu^2$, and change only the sum:
\[
S_n(\nu)=\sum_{k\ge1}\nu^kR(\nu^{2k})-\sum_{k\ge1}\nu^{-n-k}R(\nu^{-2n-2k}).
\]
The weights turn the $q$-zeta values into the $W_j(\nu)$, the minus sign removes the even $j$, and $j=1$ survives
(Lemma~\ref{lem:expansion}); the reciprocity under $\nu\mapsto1/\nu$ holds for all odd $j$, $j=1$ included
(Lemma~\ref{lem:recip}). Coefficients, decay and denominators change only by factors $e^{O(n)}$, so $\tau$ is unchanged.

We cite \cite{Kri26c} for the properties of $R_n$ and prove what is new. Nothing is formalised. Besides
\cite{Kri26c} the proofs use Nesterenko's criterion \cite{Nes85,FZ10,KRZ06} and the asymptotic
$\sum_{\ell\le n}\eu(\ell)=3n^2/\pi^2+O(n\log n)$ \cite[Theorem~330]{HW08}; Corollary~\ref{cor:24} also uses
\cite{Kri26d}.

\section{The change of basis}\label{sec:basis}

\begin{lemma}\label{lem:basis}
Let $\eta>1$ be a unit of norm $+1$ of a real quadratic field, with trace $a$ and Lucas sequence $(U_n)$, let
$\delta\in\{1,-1\}$, $\nu=\delta/\eta$, and let $d$ be the squarefree part of $a^2-4$. For odd $l\ge1$,
\begin{equation}\label{eq:basis}
\sum_{n\ge1}\frac{\delta^n}{U_n^l}=(\eta-\eta^{-1})^l\,V_l,\qquad
V_l:=\sum_{n\ge1}\frac{\nu^{nl}}{(1-\nu^{2n})^l}=\sum_{\substack{m\ge1\\ m\text{ odd}}}\cP_l(m)\frac{\nu^m}{1-\nu^m},
\end{equation}
where $\cP_l(m)=\prod_{i}(m^2-i^2)/(2^{l-1}(l-1)!)$, the product over odd $i$ with $1\le i\le l-2$. Hence
$V_l=\sum_{j}a_{l,j}W_j(\nu)$, over odd $j\le l$, with $a_{l,j}=[m^{j-1}]\cP_l\in\QQ$ and $a_{l,l}\ne0$; and for every
odd $L\ge1$,
\[
\spn_\QQ\Bigl(1,\sum_n\frac{\delta^n}{U_n},\dots,\sum_n\frac{\delta^n}{U_n^L}\Bigr)
=\spn_\QQ\bigl(1,\sqrt d\,W_1(\nu),\dots,\sqrt d\,W_L(\nu)\bigr).
\]
\end{lemma}

\begin{proof}
Since $1/U_n^l=(\eta-\eta^{-1})^l\eta^{-nl}(1-\eta^{-2n})^{-l}$ and $l$ is odd, $\delta^n\eta^{-nl}=\nu^{nl}$ and
$\eta^{-2n}=\nu^{2n}$. Expanding $(1-\nu^{2n})^{-l}$ and summing over $n$ (absolutely convergent),
$V_l=\sum_{i\ge0}\binom{i+l-1}{l-1}\nu^{l+2i}/(1-\nu^{l+2i})$. With $m=l+2i$,
$\binom{(m-l)/2+l-1}{l-1}=\prod_{t=1}^{l-1}(m-l+2t)/(2^{l-1}(l-1)!)=\cP_l(m)$, since the factors $m-l+2t$ are the
numbers $m\pm i$, $i$ odd, $i\le l-2$. As $\cP_l$ vanishes at $m=1,3,\dots,l-2$, the sum may run over all odd $m$.
$\cP_l$ is even of degree $l-1$ with leading coefficient $1/(2^{l-1}(l-1)!)$, which gives the triangular expansion.
Finally $(\eta-\eta^{-1})^2=a^2-4$, so $(\eta-\eta^{-1})^l=(a^2-4)^{(l-1)/2}f\sqrt d$ with $f\in\QQ^\times$.
\end{proof}

For example $V_3=(W_3-W_1)/8$ and $V_5=(9W_1-10W_3+W_5)/384$.

\begin{remark}\label{rem:equiv}
By Lemma~\ref{lem:basis}, Theorem~\ref{thm:lucas} for $(a,\delta)$ is Theorem~\ref{thm:lambert} at $\nu=\delta/\eta$.
Conversely, for $\nu$ as in Theorem~\ref{thm:lambert}, $\eta=1/|\nu|>1$ is a unit of norm $+1$, its trace
$a=\eta+\eta^{-1}$ is an integer $>2$, and $\nu=\delta/\eta$ with $\delta$ the sign of $\nu$. Since $\eta\in K\setminus\QQ$, $\QQ(\sqrt{a^2-4})=K$, so the
squarefree $d$ of Lemma~\ref{lem:basis} is that of Theorem~\ref{thm:lambert}.
\end{remark}

\section{What is used from \texorpdfstring{\cite{Kri26c}}{[Kri26c]}}\label{sec:reused}

From now on $A\ge4$ is even, $1\le r<A/2$, $n\ge1$ and $e=(A-2r)n/2\in\ZZ$. Write $(x;q)_m=\prod_{i=0}^{m-1}(1-xq^i)$,
$\Phi_\ell$ for the $\ell$-th cyclotomic polynomial, $d_n(q)=\prod_{\ell\le n}\Phi_\ell(q)$, $\eu$ for Euler's function
and $\Tot(n)=\sum_{\ell\le n}\eu(\ell)$. Let
\[
R(T)=R_n(T;q)=\frac{(q;q)_n^{A-2r}\,(q^{-rn}T;q)_{rn}\,(q^{n+1}T;q)_{rn}\,T^e}{(T;q)_{n+1}^A}
\]
be the rational function \cite[(2.1)]{Kri26c}, with partial fractions \cite[(3.1)]{Kri26c}
\[
R(T)=\sum_{j=0}^n\sum_{s=1}^A\frac{c_{s,j}(q)}{(1-q^jT)^s},\qquad c_{s,j}\in\QQ(q).
\]
We use the following statements of \cite{Kri26c} verbatim. Items (a)--(c) are identities for an indeterminate $q$;
(d) and (e) hold for every complex $q$ with $0<|q|<1$, where $\kappa=|q|$; (f) holds for every unit $q$ of norm $+1$ of
a real quadratic field with $0<|q|<1$.
\begin{enumerate}
\item[(a)] \cite[Lemma~2.1]{Kri26c}: $R(q^{-n}/T)=q^{An/2}T^AR(T)$.
\item[(b)] \cite[Corollary~3.1]{Kri26c}: $c_{s,j}(1/q)=q^{-e}c_{s,n-j}(q)$.
\item[(c)] \cite[Lemma~3.2]{Kri26c}: $d_n(q)^{A-s}c_{s,j}(q)\in\ZZ[q^{\pm1}]$; and $1-q^{\pm m}$ divides $d_n(q)$ in
$\ZZ[q^{\pm1}]$ for $1\le m\le n$ \cite[\S3]{Kri26c}.
\item[(d)] The proof of \cite[Lemma~6.1]{Kri26c}: with $c_\pm=\prod_{i\ge1}(1\pm\kappa^i)$ and $C=(c_+/c_-)^{2A}$,
$R(q^k)=0$ for $1\le k\le rn$, and $C^{-1}\kappa^{ke}\le|R(q^k)|\le C\kappa^{ke}$ for $k\ge rn+1$.
\item[(e)] \cite[Lemma~9.2]{Kri26c}: with $\rho=(1-\kappa)/2$ and constants $c_+,\gamma_\pm>0$ depending only on
$\kappa$,
\[
|c_{s,j}(q)|\le\rho^{s-A(j+1)}c_+^{A-2r+1}\gamma_+\gamma_-^{-A}(1+\rho)^{rn+e}\kappa^{-\mathcal E(j)},
\]
where $\mathcal E(j)\le(A+4r^2)n^2/8+rn/2$.
\item[(f)] \cite[Lemma~7.1, Remark~7.2, and \S9 before (9.2)]{Kri26c}: $\sigma(d_n(q))=d_n(1/q)=-q^{-\Tot(n)}d_n(q)$,
$\log|d_n(q)|=O(n)$, and $\Tot(n)=3n^2/\pi^2+O(n\log n)$ \cite[Theorem~330]{HW08}.
\end{enumerate}
We also use the trace argument of \cite[Lemma~9.3(a)]{Kri26c}: $\Tr_{K/\QQ}(x/\sqrt d)\in\ZZ$ for $x\in\cO_K$, $d$
squarefree; and Nesterenko's criterion as stated in \cite[\S9, proof of Theorem~1.1]{Kri26c}, from \cite{Nes85},
\cite[Theorem~A]{FZ10}, \cite[Proposition~2]{KRZ06}: \emph{if $\vartheta_1,\dots,\vartheta_N$ are real and there are
integers $p_{j,n}$ with $\frac1{n^2}\log|\sum_jp_{j,n}\vartheta_j|\to\alpha<0$ and
$\limsup_n\frac1{n^2}\log|p_{j,n}|\le\beta$ for every $j$, then $\dim_\QQ\sum_j\QQ\vartheta_j\ge1-\alpha/\beta$.}

We apply all of this at $q=\nu^2$ with $\nu$ a unit of norm $+1$, $0<|\nu|<1$; then $q$ is a unit of norm $+1$ with
$0<q<1$ and $\QQ(q)=K$. The sums $S_n$ and coefficients $P_l$, $P_0$ of \cite{Kri26c} are not used; ours are defined
below. (In \cite[\S9]{Kri26c} the letter $\nu$ denotes $\log(1/|q|)$; here we write $\lambda=\log(1/\kappa)$.)

Let $\cR_n=\QQ[\nu,\nu^{-1},d_n(\nu^2)^{-1}]$ for an indeterminate $\nu$. By (c), $c_{s,j}(\nu^2)\in\cR_n$. Since
the identity $d_n(1/q)=-q^{-\Tot(n)}d_n(q)$ of (f) holds in $\QQ(q)$ (see also \cite[\S4]{Kri26c}), $\cR_n$ is stable
under $\nu\mapsto1/\nu$, and evaluation at $\nu\in\CC$ with $0<|\nu|\ne1$ is a ring homomorphism
$\cR_n\to\CC$, since the roots of $d_n(\nu^2)$ are roots of unity.

\section{The weighted bilateral forms}\label{sec:forms}

Let $\nu\in\CC$, $0<|\nu|<1$, $q=\nu^2$ and $\kappa=|q|$, and let $S_n=S_n(\nu)$ be as in the introduction. No argument
is a pole, and by (a), $\nu^{-n-k}R(q^{-n-k})=\nu^{-n-k}q^{A(n/2+k)}R(q^k)=\nu^k\nu^{(A-1)(n+2k)}R(q^k)$, so by (d)
both series converge absolutely. For $s\ge1$ let $p_s(\mu)=\prod_{t=1}^{s-1}(\mu+2t-1)/(2^{s-1}(s-1)!)$, so that
$p_s(2i+1)=\binom{i+s-1}{s-1}$; $p_s$ has degree $s-1$, nonnegative coefficients, and $p_s(1)=1$. For odd $l$ with
$1\le l\le A-1$ put, with $c_{s,j}=c_{s,j}(\nu^2)$ and sums over $1\le s\le A$, $0\le j\le n$,
\[
P_l=2\sum_{s,j}c_{s,j}\nu^{-j}[\mu^{l-1}]p_s(\mu),\qquad P_0=\sum_{s,j}c_{s,j}\nu^{-j}B_{s,j},
\]
\[
B_{s,j}=-\sum_{t=1}^j\nu^t(1-q^t)^{-s}+\sum_{m=1}^{n-j}\nu^{-m}(1-q^{-m})^{-s}.
\]
By (c), $P_l,P_0\in\cR_n$.

\begin{lemma}[expansion]\label{lem:expansion}
For $0<|\nu|<1$, $S_n=P_0+\sum_lP_l\,W_l(\nu)$, the sum over odd $l$ with $1\le l\le A-1$.
\end{lemma}

\begin{proof}
\emph{Positive side.} By the partial fractions and with $m=j+k$,
\[
\sum_{k\ge1}\frac{\nu^k}{(1-q^{j+k})^s}=\nu^{-j}\Bigl[\sum_{m\ge1}-\sum_{m=1}^j\Bigr]\frac{\nu^m}{(1-\nu^{2m})^s},
\]
\[
\sum_{m\ge1}\frac{\nu^m}{(1-\nu^{2m})^s}=\sum_{\mu\text{ odd}}\frac{p_s(\mu)\nu^\mu}{1-\nu^\mu},
\]
by expanding $(1-\nu^{2m})^{-s}=\sum_i\binom{i+s-1}{s-1}\nu^{2mi}$ and putting $\mu=2i+1$.

\emph{Negative side.} With $m=n+k-j$, so that $\nu^{-n-k}=\nu^{-j}\nu^{-m}$,
\[
\sum_{k\ge1}\nu^{-n-k}(1-q^{j-n-k})^{-s}=\nu^{-j}\Bigl[\sum_{m\ge1}-\sum_{m=1}^{n-j}\Bigr]\nu^{-m}(1-q^{-m})^{-s}.
\]
Here
\[
\frac{\nu^{-m}}{(1-\nu^{-2m})^s}=\frac{(-1)^s\nu^{m(2s-1)}}{(1-\nu^{2m})^s}=(-1)^s\sum_{i\ge0}\binom{i+s-1}{s-1}
\nu^{m(2i+2s-1)}.
\]
For $\mu=2i+2s-1$, $p_s(-\mu)=(-1)^{s-1}\binom{i+s-1}{s-1}$, and $p_s(-\mu)=0$ for odd $\mu\le2s-3$. Hence
$\sum_{m\ge1}\nu^{-m}(1-q^{-m})^{-s}=-\sum_{\mu\text{ odd}}p_s(-\mu)\nu^\mu/(1-\nu^\mu)$.

\emph{Difference.} Altogether
\[
S_n=\sum_{s,j}c_{s,j}\nu^{-j}\Bigl[\sum_{\mu\text{ odd}}\bigl(p_s(\mu)+p_s(-\mu)\bigr)\frac{\nu^\mu}{1-\nu^\mu}
+B_{s,j}\Bigr],
\]
and $p_s(\mu)+p_s(-\mu)=2\sum_{\lambda\text{ even}}[\mu^\lambda]p_s\cdot\mu^\lambda$ with $\lambda\le s-1\le A-1$, so
$\lambda\le A-2$. Summing over $\mu$ gives $\sum_lP_lW_l$ with $l=\lambda+1$. All rearrangements are of absolutely
convergent double series.
\end{proof}

No relation such as $\sum_{s,j}c_{s,j}=0$ is used, since the weights make every series converge. The term $\lambda=0$
gives $W_1$; a one-sided weighted sum would keep the even $W$'s as well.

\begin{lemma}[reciprocity]\label{lem:recip}
In $\cR_n$: $P_l(1/\nu)=\nu^{n-2e}P_l(\nu)$ for every odd $l$, $l=1$ included, and $P_0(1/\nu)=-\nu^{n-2e}P_0(\nu)$.
\end{lemma}

\begin{proof}
The substitution $\nu\mapsto1/\nu$ is $q\mapsto1/q$, so $c_{s,j}(\nu^{-2})=\nu^{-2e}c_{s,n-j}(\nu^2)$ by (b). With
$j'=n-j$,
\[
P_l(1/\nu)=2\sum_{s,j}\nu^{-2e}c_{s,n-j}\nu^j[\mu^{l-1}]p_s=\nu^{n-2e}\cdot2\sum_{s,j'}c_{s,j'}\nu^{-j'}
[\mu^{l-1}]p_s.
\]
For $P_0$, term by term,
\[
B_{s,j}(1/\nu)=-\sum_{t=1}^j\nu^{-t}(1-q^{-t})^{-s}+\sum_{m=1}^{n-j}\nu^m(1-q^m)^{-s}=-B_{s,n-j}(\nu),
\]
so
\[
P_0(1/\nu)=\sum_{s,j}\nu^{-2e}c_{s,n-j}\,\nu^j\bigl(-B_{s,n-j}(\nu)\bigr)=-\nu^{n-2e}P_0(\nu).\qedhere
\]
\end{proof}

If $\nu$ is a unit of norm $+1$ in $K$, then $\sigma\nu=1/\nu$, so $\sigma(f(\nu))=f(1/\nu)$ for $f\in\cR_n$, and
\begin{equation}\label{eq:sigmaP}
\sigma\bigl(P_l(\nu)\bigr)=\nu^{n-2e}P_l(\nu),\qquad\sigma\bigl(P_0(\nu)\bigr)=-\nu^{n-2e}P_0(\nu).
\end{equation}
Heuristically, $W_j(1/\nu)=-W_j(\nu)-(1-2^{j-1})\zeta(1-j)$ formally, and the constant vanishes for every odd $j$,
including $j=1$ (where $1-2^0=0$): all $W_j$ behave as anti-invariant, which is why $\sqrt d\,W_j$ is the right twist.

\begin{lemma}[denominators]\label{lem:den}
Put $F_A=2^{A-1}(A-1)!$. Then, in $\cR_n$, $F_A\,d_n(\nu^2)^{A-l}P_l\in\ZZ[\nu^{\pm1}]$ for odd $1\le l\le A-1$, and
$d_n(\nu^2)^AP_0\in\ZZ[\nu^{\pm1}]$. Hence $D_n:=F_A\,d_n(\nu^2)^A$ satisfies $D_nP_l,D_nP_0\in\ZZ[\nu^{\pm1}]$.
\end{lemma}

\begin{proof}
Write $d_n=d_n(\nu^2)$. Since $2^{s-1}(s-1)!\,p_s\in\ZZ[\mu]$ and $2^{s-1}(s-1)!$ divides $F_A$ for $s\le A$, we have
$F_A[\mu^\lambda]p_s\in\ZZ$, and $[\mu^\lambda]p_s=0$ unless $\lambda\le s-1$. So only $s\ge l$ contributes to $P_l$,
and then $F_Ad_n^{A-l}c_{s,j}\nu^{-j}[\mu^{l-1}]p_s=d_n^{s-l}(d_n^{A-s}c_{s,j})\nu^{-j}F_A[\mu^{l-1}]p_s$ lies in
$\ZZ[\nu^{\pm1}]$ by (c). For $P_0$: $1-q^t$ divides $d_n$ for $1\le t\le n$ by (c), and
$(1-q^{-t})^{-s}=(-q^t)^s(1-q^t)^{-s}$, so $d_n^sB_{s,j}\in\ZZ[\nu^{\pm1}]$, and
$d_n^Ac_{s,j}\nu^{-j}B_{s,j}=(d_n^{A-s}c_{s,j})(d_n^sB_{s,j})\nu^{-j}$.
\end{proof}

\section{Coefficients and decay}\label{sec:size}

\begin{lemma}[coefficients]\label{lem:coef}
Let $\nu\in\CC$, $0<|\nu|<1$, $\kappa=|\nu|^2$, $\rho=(1-\kappa)/2$ and
$\Gamma_n=\sum_{j=0}^n\sum_{s=1}^A|\nu|^{-j}|c_{s,j}(\nu^2)|$. For every odd $l$ with $1\le l\le A-1$,
$|P_l(\nu)|\le2\Gamma_n$ and $|P_0(\nu)|\le n|\nu|(1-\kappa)^{-A}\Gamma_n$, and
\[
\Gamma_n\le(n+1)A\,|\nu|^{-n}\rho^{-A(n+1)}c_+^{A-2r+1}\gamma_+\gamma_-^{-A}(1+\rho)^{rn+e}
\kappa^{-(A+4r^2)n^2/8-rn/2}.
\]
Consequently, with an implied constant depending only on $A$, $r$ and $|\nu|$,
\begin{equation}\label{eq:coef}
\log\max\bigl(|P_0(\nu)|,\max_l|P_l(\nu)|\bigr)\le\frac{A+4r^2}8\,n^2\lambda+O(n).
\end{equation}
\end{lemma}

\begin{proof}
Apply (e) at $q=\nu^2$. Since $\rho,\kappa<1$ and $s\ge1$, $\rho^{s-A(j+1)}\le\rho^{-A(n+1)}$ and
$\kappa^{-\mathcal E(j)}\le\kappa^{-(A+4r^2)n^2/8-rn/2}$; with $|\nu|^{-j}\le|\nu|^{-n}$ and $(n+1)A$ terms this gives
the bound for $\Gamma_n$. The coefficients of $p_s$ are nonnegative with sum $p_s(1)=1$, so $|[\mu^{l-1}]p_s|\le1$ and
$|P_l|\le2\Gamma_n$. For $1\le t\le n$, $|\nu^t(1-q^t)^{-s}|\le|\nu|(1-\kappa)^{-A}$ and
$|\nu^{-t}(1-q^{-t})^{-s}|=|\nu|^{t(2s-1)}|1-q^t|^{-s}\le|\nu|(1-\kappa)^{-A}$; as $B_{s,j}$ has $n$ terms, this gives
the bound for $P_0$. All factors except $\kappa^{-(A+4r^2)n^2/8}$ are $e^{O(n)}$, since $|\nu|^{-n}=\kappa^{-n/2}$.
\end{proof}

\begin{lemma}[decay]\label{lem:size}
Fix $\nu\in\CC$ with $0<|\nu|<1$. For all large $n$, $S_n(\nu)\ne0$ and
\[
\log|S_n(\nu)|=-(rn+1)\bigl(e+\tfrac12\bigr)\lambda+O(1)=-\frac{r(A-2r)}2\,n^2\lambda+O(n).
\]
\end{lemma}

\begin{proof}
By (d) and the computation at the start of Section~\ref{sec:forms},
$S_n=\sum_{k\ge rn+1}\nu^k(1-\nu^{(A-1)(n+2k)})R(q^k)$. For large $n$, $|\nu|^{(A-1)(n+2rn+2)}\le\frac12$, so each
factor $1-\nu^{(A-1)(n+2k)}$ has modulus in $[\frac12,\frac32]$, and $|\nu^kR(q^k)|\in[C^{-1},C]\,\kappa^{k(e+1/2)}$ by
(d). So the term $k=rn+1$ has modulus at least $(2C)^{-1}\kappa^{(rn+1)(e+1/2)}$, and the others have total modulus at
most $\frac32C\kappa^{(rn+2)(e+1/2)}/(1-\kappa^{e+1/2})$. The ratio of these bounds tends to $0$ as $e\to\infty$, so
$|S_n|\in[(4C)^{-1},4C]\,\kappa^{(rn+1)(e+1/2)}$ for large $n$; and $(rn+1)(e+\frac12)=\frac12r(A-2r)n^2+O(n)$.
\end{proof}

\section{Proof of the theorems}\label{sec:proof}

Let $d$, $K$, $\nu$ be as in Theorem~\ref{thm:lambert}, $q=\kappa=\nu^2$, $\lambda=\log(1/\kappa)$, and
$D_n=F_Ad_n(q)^A\in\ZZ[\nu^{\pm1}]\subset\cO_K$ as in Lemma~\ref{lem:den}. By (f), $|\sigma D_n|=\kappa^{-A\Tot(n)}
|D_n|$ and $\log|D_n|=O(n)$, so
\begin{equation}\label{eq:norm}
\log|\Nm D_n|=\log|D_n\,\sigma D_n|=\frac{3A}{\pi^2}n^2\lambda+O(n\log n).
\end{equation}
\emph{Balancing} (as in \cite[(9.3)]{Kri26c}). Put $\varrho_n=|\nu|^{n-2e}|\sigma D_n|/|D_n|$, and let $m=m_n\in\ZZ$ be
the unique integer with
\begin{equation}\label{eq:balance}
2\le|\nu|^{2m}\varrho_n<2|\nu|^{-2}.
\end{equation}
Put $D_n'=\nu^{-m}D_n\in\cO_K$ and $M_n=|\nu|^{n-2e}|\sigma D_n'|$. Since $\sigma\nu=1/\nu$,
$M_n/|D_n'|=|\nu|^{2m}\varrho_n\in[2,2|\nu|^{-2})$; so $|D_n'|\le M_n/2$ and $M_n^2=(M_n/|D_n'|)\,|\nu|^{n-2e}|\Nm D_n|$,
whence by \eqref{eq:norm}
\begin{equation}\label{eq:Mn}
\log M_n=\frac{3A}{2\pi^2}n^2\lambda+O(n\log n).
\end{equation}
For odd $l$ with $1\le l\le A-1$ let $\ell_{0,n}=\Tr_{K/\QQ}(D_n'P_0(\nu))$, $\ell_{l,n}=\Tr_{K/\QQ}(D_n'P_l(\nu)/\sqrt d)$
and $L_n=\ell_{0,n}+\sum_l\ell_{l,n}\sqrt d\,W_l(\nu)$.

\begin{lemma}\label{lem:trace}
\textup{(a)} $\ell_{0,n},\ell_{l,n}\in\ZZ$.
\textup{(b)} $L_n=\bigl(D_n'-\nu^{n-2e}\sigma D_n'\bigr)S_n(\nu)$.
\textup{(c)} For large $n$, $L_n\ne0$ and $\log|L_n|=\bigl(\frac{3A}{2\pi^2}-\frac{r(A-2r)}2\bigr)n^2\lambda+O(n\log n)$.
\textup{(d)} $\log\max\bigl(|\ell_{0,n}|,\max_l|\ell_{l,n}|\bigr)\le\bigl(\frac{3A}{2\pi^2}+\frac{A+4r^2}8\bigr)n^2\lambda
+O(n\log n)$.
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:den}, $D_n'P_0(\nu),D_n'P_l(\nu)\in\cO_K$; use $\Tr(\cO_K)\subset\ZZ$ and the trace argument of
Section~\ref{sec:reused}.
(b) Write $\Tr(z)=z+\sigma z$. The terms $z$ add up to $D_n'S_n$ by Lemma~\ref{lem:expansion}. By \eqref{eq:sigmaP} and
$\sigma\sqrt d=-\sqrt d$, the conjugate terms are $\sigma(D_n'P_0)=-\nu^{n-2e}\sigma(D_n')P_0$ and
$\sigma(D_n'P_l/\sqrt d)\sqrt d\,W_l=-\nu^{n-2e}\sigma(D_n')P_lW_l$, which add up to $-\nu^{n-2e}\sigma(D_n')S_n$.
(c) $|D_n'-\nu^{n-2e}\sigma D_n'|\in[M_n-|D_n'|,M_n+|D_n'|]\subset[\frac12M_n,\frac32M_n]$; use Lemma~\ref{lem:size}
and \eqref{eq:Mn}.
(d) $|\ell_{0,n}|\le(|D_n'|+M_n)|P_0|\le\frac32M_n|P_0|$, and likewise $|\ell_{l,n}|\le\frac32M_n|P_l|/\sqrt d$. Use
\eqref{eq:coef} and \eqref{eq:Mn}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lambert}]
Apply Nesterenko's criterion to the $A/2+1$ numbers $1$ and $\sqrt d\,W_j(\nu)$, $j=1,3,\dots,A-1$, and to the
forms $L_n$, which are defined for every $n\ge1$. By Lemma~\ref{lem:trace}(c), (d), whose first estimate is two-sided because
Lemma~\ref{lem:size} and the asymptotic in (f) are,
\[
\alpha=\Bigl(\frac{3A}{2\pi^2}-\frac{r(A-2r)}2\Bigr)\lambda,\qquad\beta=\Bigl(\frac{3A}{2\pi^2}+\frac{A+4r^2}8\Bigr)
\lambda>0.
\]
If $\alpha\ge0$ then $\tau(A,r)\le0$ and there is nothing to prove. Otherwise the dimension is at least
\[
1-\frac\alpha\beta=1+\frac{r(A-2r)/2-3A/(2\pi^2)}{3A/(2\pi^2)+(A+4r^2)/8}=1+\tau(A,r).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lucas}]
By Lemma~\ref{lem:basis} at $\nu=\delta/\eta$, the span in Theorem~\ref{thm:lucas} is that of
Theorem~\ref{thm:lambert}, with $d$ the squarefree part of $a^2-4$. The asymptotic is \cite[proof of
Corollary~1.2]{Kri26c}: with $t=\sqrt{12+\pi^2}/(2\pi)$ and $r=\lceil t\sqrt A\rceil$ (admissible for $A\ge6$),
$\tau(A,r)/\sqrt A\to4\pi^2t/(12+\pi^2+4\pi^2t^2)=\pi/\sqrt{12+\pi^2}$. If at most $u$ of the sums with odd $l\le A-1$
were irrational, the span would have dimension at most $u+1$; this gives the count, and $\max_r\tau(A,r)\to\infty$.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:24} and~\ref{cor:examples}]
Let $V$ be the span of Theorem~\ref{thm:lucas} at $A=A_k$, so $\dim V\ge k$ by Corollary~\ref{cor:table}. As $V$ is
$V_3$ plus the span of the sums with $5\le l\le A_k-1$, and $\dim V_3=3$ by \cite[Theorem~1.1]{Kri26d} (its case
$(P,Q)=(a,1)$, for both $\delta$; in its Lean statement $(a,E)=(a,-1)$), $\dim V/V_3\ge k-3$; (1) and (2) are $k=4$ and $k=5$. For Corollary~\ref{cor:examples}:
$F_{2n}$ is the sequence with $a=3$; for even $k$, $F_{kn}=F_kU_n$ with $\eta=\varphi^k$ and $a=L_k$, so
$\sum_n\delta^n/F_{kn}^l=F_k^{-l}\sum_n\delta^n/U_n^l$; and $\cP_{2n}=2U_n$ with $a=6$.
\end{proof}

\section{Thresholds and computations}\label{sec:thresholds}

\begin{proof}[Proof of Corollary~\ref{cor:table}]
Since $12A+\pi^2(A+4r^2)>0$, the inequality $1+\tau(A,r)>k-1$ is equivalent to
\[
\pi^2\bigl[4r(A-2r)-(k-2)(A+4r^2)\bigr]>12A(k-1).
\]
For $2\le k\le11$, every even $A\le A_k$ and every $1\le r<A/2$, this inequality was decided in exact rational
arithmetic from $3.14159265358979<\pi<3.14159265358980$ (no case was left undecided), with the results stated; for
example $\max_r(1+\tau(22,r))=2.9499<3$.
\end{proof}

From $k=7$ ($A_7=88$) on, two values of $r$ reach the threshold at $A_k$ (at $A=234$, $r=11$ gives $10.0208$), and
$A_{12}=282$. The ratio
$\max_r(1+\tau(A,r))/\sqrt A$ is $0.6475$, $0.6635$, $0.6691$, $0.6709$ at $A=10^2,\dots,10^5$.

\subsection*{Computations}
The ancillary files contain scripts (python-flint, mpmath) and logs in two independent sets, the author's
(\file{anc/}) and those of the AI referee pass described under Provenance, written without the author's code
(\file{anc/referee/}). Only the threshold
certification (\file{manyu\_opt.py}, Arb balls; \file{referee/ref\_opt.py}, exact rationals) enters a proof. The other
checks confirm Lemma~\ref{lem:basis} ($a\le7$, $l\le23$), Lemmas~\ref{lem:recip} and~\ref{lem:den} exactly in
$\QQ(\nu)$ (35 triples $(A,r,n)$, $A\le24$), and, at five units such as $\pm\varphi^{-2}$ and $2-\sqrt3$ with
$(A,r)$ up to $(24,3)$ (120 rows, 8000 bits), the integrality of the $\ell$'s, Lemmas~\ref{lem:expansion},
\ref{lem:coef}, \ref{lem:size} and~\ref{lem:trace}(b); the referee repeated the last group in 44 rows and computed the
denominator profiles of Remark~\ref{rem:limits}(c).

\section{Remarks and limits}\label{sec:limits}

\begin{remark}\label{rem:limits}
(a) \emph{Norm $-1$.} For $F_n$, $\cP_n$, and $F_{kn}$ with $k$ odd, the unit has norm $-1$, Galois conjugation acts
as $\nu\mapsto-1/\nu$, and Lemma~\ref{lem:recip} gives no relation between $\sigma(P_l(\nu))$ and $P_l(\nu)$. These
sequences are not covered; for them the results we know concern $l\le3$ \cite{AJ89,Kri26a,Kri26b,Twin26,Kri26d}.

(b) \emph{Single values.} The theorems decide no individual sum such as $\sum_n1/U_n^5$, and do not say which $l$ give
irrational values. We see no way to eliminate $W_1$ and $W_3$ from the forms $L_n$ without multiplying their
coefficients by factors $e^{cn^2}$ with $c>0$.

(c) \emph{Sharper thresholds.} At $q=1/p$ the bounds of \cite{KRZ06} were improved by saving one power of $d_n$
\cite{JM10} and by a refinement of Nesterenko's criterion \cite{FZ10}; we have not adapted either. A full power of
$d_n(\nu^2)$ cannot be saved in Lemma~\ref{lem:den}: in every case we computed exactly (in $\QQ(\nu)$, $A\le24$) the
denominator of $P_0$ contains $\Phi_{2n}(\nu)^A$, so $d_n(\nu^2)^{A-1}P_0\notin\ZZ[\nu^{\pm1}]$ there. In these cases
the exponent $A$ occurs only at $\Phi_{2\ell}(\nu)$ with $\ell$ in roughly $(2n/3,n]$ and at a few small indices, so a
partial saving is not excluded.

(d) \emph{Odd $A$.} We have not proved a version of the construction for odd $A$ (then $e$ is a half-integer for odd
$n$). Such a version, with the same function $\tau$, would give nothing new. For fixed $r\ge1$,
\[
\tau(A,r)=\frac{(4\pi^2r-12)A-8\pi^2r^2}{(12+\pi^2)A+4\pi^2r^2}
\]
is a M\"obius function of $A$ whose denominator is positive for $A>0$ and whose determinant
$(4\pi^2r-12)\cdot4\pi^2r^2+8\pi^2r^2(12+\pi^2)$ is positive, so it is strictly increasing in $A$. Moreover $r<A/2$
implies $r<(A+1)/2$. Hence $\tau(A,r)<\tau(A+1,r)$, and Theorem~\ref{thm:lambert} at the even number $A+1$ concerns
the same numbers $\sqrt d\,W_1,\sqrt d\,W_3,\dots,\sqrt d\,W_A$.
\end{remark}

\section{Related work}\label{sec:related}

Andr\'e-Jeannin proved that $\sum_nx^n/w_n$ is irrational for a class of binary recurrences that includes every
$U_n(P,\pm1)$ with $x=\pm1$, in particular $\sum_n\delta^n/U_n\notin\QQ$ \cite{AJ89}. Tachiya \cite{Tac04} proved
irrationality results for weight-one Lambert series at algebraic integers of Pisot type; Bundschuh and
V\"a\"an\"anen \cite{BV05} proved linear independence results for such series, with applications to reciprocal sums of
Fibonacci and Lucas numbers, and \cite{BV05b} treats mixed weights one and two at rational bases; Duverney, Suzuki and
Tachiya \cite{DST20} proved linear independence results for reciprocal sums of Fibonacci and Lucas numbers along certain
sequences of indices. For both signs of the norm the even powers $\sum_nU_n^{-2s}$ are transcendental \cite{DNNS97}, and
their algebraic relations are known \cite{ESS07,ESS12}; these are values of quasi-modular forms, to which Nesterenko's
theorem \cite{Nes96} applies. Wang \cite{Wan25} expresses $\sum_nn^pU_n^{-s}$ through derivatives of Eisenstein series
when $p\equiv s\pmod2$ (norm $+1$) and when $p$, $s$ are even (norm $-1$); the sums $\sum_nU_n^{-l}$, $l$ odd, of this
note are outside these parity classes, and we know of no such expression for them or for their alternating versions.

At $q=1/p$ with $p\in\ZZ\setminus\{0,\pm1\}$, Krattenthaler, Rivoal and Zudilin proved a lower bound of order $\sqrt A$
for the dimension of the span of $1,\zeta_q(3),\zeta_q(5),\dots,\zeta_q(A-1)$ \cite{KRZ06}, refined in \cite{JM10,FZ10}. The
analogue at real quadratic units for $\sqrt d\,\zeta_q(l)$ is \cite{Kri26c}, of which this note is a variant.

For weight three, the author proved $\sum_n1/F_n^3\notin\QQ$ and $\sum_n1/U_n^3\notin\QQ$ for all real quadratic units
\cite{Kri26a,Kri26b}, and the linear independence of $1,\sum_n\delta^n/U_n,\sum_n(\delta\varepsilon)^n/U_n^3$, with
$\varepsilon$ the norm of the unit \cite{Kri26d}, all with Lean formalisations. The Hexagon contributor twinheterodox
posted neighbouring results of weight at most three: the alternating sums $\sum_n(-1)^{n-1}/U_n^3$ \cite{Twin26}, the
weight-three Lambert sum $\sum_nn^2/(b^n-1)$ at Pisot, Salem and other algebraic bases \cite{Twi26,Twi26c}, a weighted
reciprocal Lucas sum \cite{Twi26d} and the reciprocal Mersenne cubes \cite{Twi26b}; these preprints are described by
their author as primarily AI-generated, have no formal proofs, and were not checked by us. None of these works treats an
odd power $l\ge5$, and in our searches of Hexagon, arXiv, GitHub and Zenodo (November 2026) we found no earlier result on
$\sum_n\delta^n/U_n^l$ for an odd $l\ge5$.

\section*{Provenance}
The construction was found by varying the summation in \cite[\S9]{Kri26c}, choosing weights so that the resulting values
are those of Lemma~\ref{lem:basis}. The proof was checked line by line in a separate whole-chain referee pass, which
rebuilt the exact computations of Section~\ref{sec:thresholds} with independent code and found no error affecting a
statement. Nothing in this note is formalised. Its external inputs are those of \cite[Theorem~1.1]{Kri26c} and the
lemmas listed in Section~\ref{sec:reused}; the Lean-verified result of \cite{Kri26d} enters only Corollary~\ref{cor:24}.
The referee pass was itself carried out by an AI model (a separate Claude session, without access to the author's
code); it is not a peer review.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the computations and to draft this text. The author
directed the project and is responsible for its content.

\bibliographystyle{amsplain}
{\small\bibliography{refs}}

@article{KRZ06,
  author  = {Krattenthaler, C. and Rivoal, T. and Zudilin, W.},
  title   = {S{\'e}ries hyperg{\'e}om{\'e}triques basiques, $q$-analogues des valeurs de la fonction z{\^e}ta et
             s{\'e}ries d'{E}isenstein},
  journal = {J. Inst. Math. Jussieu},
  volume  = {5},
  number  = {1},
  year    = {2006},
  pages   = {53--79},
  note    = {arXiv:math/0311033},
}

@article{JM10,
  author  = {Jouhet, F. and Mosaki, E.},
  title   = {Irrationalit{\'e} aux entiers impairs positifs d'un $q$-analogue de la fonction z{\^e}ta de {R}iemann},
  journal = {Int. J. Number Theory},
  volume  = {6},
  year    = {2010},
  pages   = {959--988},
}

@article{FZ10,
  author  = {Fischler, S. and Zudilin, W.},
  title   = {A refinement of {N}esterenko's linear independence criterion with applications to zeta values},
  journal = {Math. Ann.},
  volume  = {347},
  year    = {2010},
  pages   = {739--763},
}

@article{Nes85,
  author  = {Nesterenko, Yu. V.},
  title   = {On the linear independence of numbers},
  journal = {Moscow Univ. Math. Bull.},
  volume  = {40},
  number  = {1},
  year    = {1985},
  pages   = {69--74},
}

@article{Nes96,
  author  = {Nesterenko, Yu. V.},
  title   = {Modular functions and transcendence questions},
  journal = {Sb. Math.},
  volume  = {187},
  number  = {9},
  year    = {1996},
  pages   = {1319--1348},
}

@book{HW08,
  author    = {Hardy, G. H. and Wright, E. M.},
  title     = {An Introduction to the Theory of Numbers},
  edition   = {Sixth},
  note      = {Revised by D. R. Heath-Brown and J. H. Silverman},
  publisher = {Oxford University Press},
  address   = {Oxford},
  year      = {2008},
}

@article{AJ89,
  author  = {Andr{\'e}-Jeannin, R.},
  title   = {Irrationalit{\'e} de la somme des inverses de certaines suites r{\'e}currentes},
  journal = {C. R. Acad. Sci. Paris S{\'e}r. I Math.},
  volume  = {308},
  number  = {19},
  year    = {1989},
  pages   = {539--541},
}

@article{DST20,
  author  = {Duverney, D. and Suzuki, Y. and Tachiya, Y.},
  title   = {Linear independence results for sums of reciprocals of {F}ibonacci and {L}ucas numbers},
  journal = {Acta Math. Hungar.},
  volume  = {162},
  number  = {1},
  year    = {2020},
  pages   = {375--392},
  doi     = {10.1007/s10474-020-01060-3},
  note    = {arXiv:1908.07290},
}

@article{Tac04,
  author  = {Tachiya, Y.},
  title   = {Irrationality of certain {L}ambert series},
  journal = {Tokyo J. Math.},
  volume  = {27},
  year    = {2004},
  pages   = {75--85},
}

@article{BV05,
  author  = {Bundschuh, P. and V{\"a}{\"a}n{\"a}nen, K.},
  title   = {Linear independence of certain {L}ambert and allied series},
  journal = {Acta Arith.},
  volume  = {120},
  number  = {2},
  year    = {2005},
  pages   = {197--209},
  doi     = {10.4064/aa120-2-7},
}

@article{BV05b,
  author  = {Bundschuh, P. and V{\"a}{\"a}n{\"a}nen, K.},
  title   = {Linear independence of $q$-analogues of certain classical constants},
  journal = {Results Math.},
  volume  = {47},
  number  = {1-2},
  year    = {2005},
  pages   = {33--44},
  doi     = {10.1007/BF03323010},
}

@article{DNNS97,
  author  = {Duverney, D. and Nishioka, {\relax Ke}. and Nishioka, {\relax Ku}. and Shiokawa, I.},
  title   = {Transcendence of {R}ogers--{R}amanujan continued fraction and reciprocal sums of {F}ibonacci numbers},
  journal = {Proc. Japan Acad. Ser. A Math. Sci.},
  volume  = {73},
  number  = {7},
  year    = {1997},
  pages   = {140--142},
  doi     = {10.3792/pjaa.73.140},
}

@article{ESS07,
  author  = {Elsner, C. and Shimomura, S. and Shiokawa, I.},
  title   = {Algebraic relations for reciprocal sums of {F}ibonacci numbers},
  journal = {Acta Arith.},
  volume  = {130},
  year    = {2007},
  pages   = {37--60},
}

@article{ESS12,
  author  = {Elsner, C. and Shimomura, S. and Shiokawa, I.},
  title   = {Algebraic relations for reciprocal sums of even terms in {F}ibonacci numbers},
  journal = {J. Math. Sci. (N.Y.)},
  volume  = {180},
  number  = {5},
  year    = {2012},
  pages   = {650--671},
  note    = {translated from Fundam. Prikl. Mat. \textbf{16} (2010), no.~5, 173--200},
  doi     = {10.1007/s10958-012-0663-0},
}

@article{Wan25,
  author  = {Wang, W.},
  title   = {Evaluation of reciprocal sums of hyperbolic functions using quasimodular forms},
  journal = {J. Math. Anal. Appl.},
  volume  = {549},
  number  = {2},
  pages   = {Paper No. 129526},
  year    = {2025},
  doi     = {10.1016/j.jmaa.2025.129526},
  note    = {arXiv:2312.16929},
}

@misc{Kri26a,
  author       = {Krisman, S.},
  title        = {The sum of the reciprocal cubes of the {F}ibonacci numbers is irrational},
  howpublished = {Hexagon 2611.00473v1, \url{https://hexagonmath.org/abs/2611.00473v1}; Lean formalisation at
                  \url{https://github.com/telaviv/fibonacci-zeta3-irrationality}},
  year         = {2026},
}

@misc{Kri26b,
  author       = {Krisman, S.},
  title        = {The reciprocal cube sums of {L}ucas sequences of quadratic units are irrational},
  howpublished = {Hexagon 2611.00491v1, \url{https://hexagonmath.org/abs/2611.00491v1}; Lean formalisation at
                  \url{https://github.com/telaviv/lucas-zeta3-irrationality}},
  year         = {2026},
}

@misc{Kri26c,
  author       = {Krisman, S.},
  title        = {Irrationality of odd $q$-zeta values at real quadratic units},
  howpublished = {Hexagon 2611.00693v1, \url{https://hexagonmath.org/abs/2611.00693v1}},
  year         = {2026},
}

@misc{Kri26d,
  author       = {Krisman, S.},
  title        = {Linear independence of reciprocal and reciprocal-cube sums of {L}ucas sequences},
  howpublished = {Hexagon preprint; Lean formalisation at
                  \url{https://github.com/telaviv/lucas-reciprocal-independence}},
  year         = {2026},
}

@misc{Twin26,
  author       = {{twinheterodox}},
  title        = {The alternating sum of reciprocal {F}ibonacci cubes is irrational},
  howpublished = {Hexagon 2611.00613v1, \url{https://hexagonmath.org/abs/2611.00613v1}},
  year         = {2026},
  note         = {Described by its author as primarily AI-generated; no formal proof},
}

@misc{Twi26,
  author       = {{twinheterodox}},
  title        = {The weight-three {L}ambert sum at the golden ratio is irrational},
  howpublished = {Hexagon 2611.00623v1, \url{https://hexagonmath.org/abs/2611.00623v1}},
  year         = {2026},
  note         = {Described by its author as primarily AI-generated; no formal proof},
}

@misc{Twi26c,
  author       = {{twinheterodox}},
  title        = {A height criterion for irrational weight-three {L}ambert sums},
  howpublished = {Hexagon 2611.00638v1, \url{https://hexagonmath.org/abs/2611.00638v1}},
  year         = {2026},
  note         = {Described by its author as primarily AI-generated; no formal proof},
}

@misc{Twi26d,
  author       = {{twinheterodox}},
  title        = {A weighted reciprocal {L}ucas sum lies outside $\mathbb{Q}(\sqrt5)$},
  howpublished = {Hexagon 2611.00639v1, \url{https://hexagonmath.org/abs/2611.00639v1}},
  year         = {2026},
  note         = {Described by its author as primarily AI-generated; no formal proof},
}

@misc{Twi26b,
  author       = {{twinheterodox}},
  title        = {The sum of the reciprocal {M}ersenne cubes is irrational},
  howpublished = {Hexagon 2611.00643v1, \url{https://hexagonmath.org/abs/2611.00643v1}},
  year         = {2026},
  note         = {Described by its author as primarily AI-generated; no formal proof},
}

\end{document}